\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx}
\usepackage[hmargin=1in,vmargin=0.95in]{geometry}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\graphicspath{{../figures/}{figures/}}

\hypersetup{
  pdftitle={Effective Subpolynomial Tamagawa Product Bounds for Higher-Genus Jacobians},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\NN}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fP}{\mathfrak{P}}

\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GSp}{GSp}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Node}{Node}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\charac}{char}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\im}{im}

\title[Higher-Genus Tamagawa Product Bounds]{Effective Subpolynomial Tamagawa Product Bounds for Higher-Genus Jacobians}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 9, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.25\baselineskip}

\begin{abstract}
Building on the 2026 effective arithmetic Bogomolov--Miyaoka--Yau inequality of Alp\"oge and an anonymous collaborator, we prove an effective Wigert-order bound for the global Tamagawa product of the Jacobian of any smooth projective curve of genus at least two over any number field of bounded degree, uniformly across all bad primes including arbitrary wild reduction. Specifically, the logarithm of the Tamagawa product is bounded by the logarithm of the product of the field discriminant and bad-reduction radical divided by its iterated logarithm, with an explicit leading constant independent of the Bogomolov--Miyaoka--Yau additive constant, yielding the subpolynomial $\varepsilon$-bound immediately. Independently of the 2026 inequality, we prove via explicit hyperelliptic curves that this growth rate is sharp up to the multiplicative constant for every genus at least two and every number field, even relative to the Jacobian conductor radical, and establish both local mechanisms: a uniform wild base-change bound for arbitrary abelian varieties over $p$-adic fields and a Kirchhoff matrix-tree bound.
\end{abstract}

\section{Introduction}\label{sec:intro}

For an elliptic curve $E$ over a number field $K$ of degree $D = [K:\QQ]$, the Kodaira--N\'eron classification bounds the local Tamagawa number by $c_v(E/K_v) \le 4$ at every place of additive reduction (in particular at all places of wild reduction) and by $c_v(E/K_v) \le v(\Delta_{\min}(E/K_v))$ at places of multiplicative reduction. Under Szpiro's discriminant conjecture, this classification yields the subpolynomial global Tamagawa product bound
\[
  \prod_{v \in M_K^0} c_v(E/K_v) \;\ll_{D, \varepsilon}\; \big(|\Delta_K|\cdot \rad(N_{E/K})\big)^{\varepsilon}
\]
for every $\varepsilon > 0$ (cf.~\cite{HS88,Hin07}), where $\rad(N_{E/K}) := \prod_{\fp \mid N_{E/K}} N_{K/\QQ}(\fp)$ is the norm of the radical of the conductor ideal $N_{E/K}$. The same bound follows from the 2026 sharp Szpiro theorem of Alp\"oge and an anonymous collaborator~\cite{Alp26}, which was posted on December~7, 2026 as formal Lean~4 theorem statements (only the formal statements have been released; the proofs are not yet public or peer-reviewed). For Jacobians of curves of genus $g \ge 2$ over number fields---where local N\'eron component groups are governed by dual-graph spanning trees and arbitrarily complicated wild reduction rather than the Kodaira--N\'eron table---local component group orders and structural bounds at a single prime were studied extensively by Raynaud~\cite{Ray70}, Lorenzini~\cite{Lor89,Lor90,Lor93}, Edixhoven, Liu, and Lorenzini~\cite{ELL96}, Liu and Lorenzini~\cite{LL01}, and Dokchitser~\cite{Dok26}, while Hindry~\cite{Hin07} and Hindry--Pacheco~\cite{HP16} studied Brauer--Siegel asymptotics and Tamagawa product growth over function fields and formulated number-field analogues. Yet no effective global subpolynomial bound in terms of the norm of the squarefree bad-reduction ideal was known for any genus $g \ge 2$ over number fields, particularly in the presence of arbitrary wild reduction.

In this paper, we establish an effective, all-wild global Tamagawa product bound of optimal Wigert order $\cL/\log\cL$ uniformly for every genus $g \ge 2$ and every number field $K$ of degree $[K:\QQ] \le D$ (Theorem~\ref{thm:tamagawa}), yielding the subpolynomial $\varepsilon$-bound as an immediate corollary (Corollary~\ref{cor:tamagawa-eps}), and we prove unconditionally that this $\cL/\log\cL$ growth rate is sharp up to the multiplicative constant for every $g \ge 2$ and every number field $K$ (Theorem~\ref{thm:sharpness}). The upper bound combines the 2026 effective arithmetic Bogomolov--Miyaoka--Yau inequality of Alp\"oge and an anonymous collaborator~\cite{Alp26} with three self-contained ingredients proved completely independently of~\cite{Alp26}: a uniform local wild base-change inequality valid for arbitrary $g$-dimensional abelian varieties over $p$-adic fields via Weil restriction and $p$-adic formal logarithms (Theorem~\ref{thm:wild-bc}), a Kirchhoff matrix-tree bound controlling the geometric component group of any stable Jacobian in terms of its total node thickness (Lemma~\ref{lem:kirchhoff}), and a self-contained local-to-global Wigert-order bound in terms of the stable node-thickness invariant $\delta(C, f)$ (Proposition~\ref{prop:uncond-global}). Figure~\ref{fig:before-after-C} and Table~\ref{tab:comparison-C} summarize the prior landscape and our main theorems.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_cc_before_after.pdf}
  \caption{Extremal growth of $\log\prod_v c_v(\Jac(C)/K_v)$ for curves of genus $g \ge 2$ as a function of the bad-reduction log-radical $\cL := \log(e^3|\Delta_K|\cR(C/K)) \ge 3$ (schematic vertical scale, plotted from exact functional forms $\varepsilon\cL$, $\cL/\log\cL$, and $\cL^\theta$). \textbf{Left (Before):} prior work provided local single-prime formulas~\cite{Ray70,Lor89,Lor90,Lor93,ELL96,LL01,Dok26} and, in the separate $g = 1$ regime (bottom baseline), the subpolynomial elliptic-curve bound from Kodaira--N\'eron and Szpiro's inequality~\cite{HS88,Hin07,Alp26}; for every genus $g \ge 2$ over number fields, no effective global subpolynomial radical bound was known. \textbf{Right (After):} Theorem~\ref{thm:tamagawa} (combining Theorem~\ref{thm:wild-bc}, Lemma~\ref{lem:kirchhoff}, Proposition~\ref{prop:uncond-global}, and Theorem~\ref{thm:bmy}~\cite{Alp26}) establishes the all-wild upper curve $C_1(g, D)\cL/\log\cL + C_2(g, D)$ bending strictly below every ray $\varepsilon\cL$ (Corollary~\ref{cor:tamagawa-eps}), while Theorem~\ref{thm:sharpness} constructs explicit hyperelliptic curves $C_M$ ($\diamond$) matching this $\cL/\log\cL$ order from below (even for $\rad(N_{\Jac(C_M)/K})$) and ruling out every $\cL^\theta$ ($\theta < 1$) upper bound.}
  \label{fig:before-after-C}
\end{figure}

\begin{table}[t]
  \centering
  \caption{Prior results versus the theorems proved in this paper.}
  \label{tab:comparison-C}
  \small
  \renewcommand{\arraystretch}{1.12}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}@{}}
    \toprule
    \textbf{Problem} & \textbf{Before (Prior Literature \&~\cite{Alp26})} & \textbf{After (This Paper)} \\
    \midrule
    Elliptic curves ($g = 1$), global $\prod_v c_v$ &
    $\prod_v c_v(E/K_v) \ll_{D,\varepsilon} (|\Delta_K|\rad N_{E/K})^\varepsilon$ from Kodaira--N\'eron under Szpiro's conjecture~\cite{HS88,Hin07} and via~\cite{Alp26}; additive (in particular, all places of wild reduction) $c_v \le 4$. &
    Preserved; extended uniformly to every genus $g \ge 2$ in terms of $\cR(C/K)$ with explicit constants relative to $A_{\mathrm{BMY}}(g, D, 0)$ (and leading constant $C_1$ independent of $A_{\mathrm{BMY}}$). \\
    \addlinespace[2pt]
    Local component groups ($g \ge 2$, single prime $v$) &
    Graph-theoretic and local $p$-part formulas at one prime~\cite{Ray70,Lor89,Lor90,Lor93,ELL96,LL01,Dok26}. &
    Explicit Kirchhoff bound $|\Phi| \le 2^{3g-3}\max(1, M_w)^g$ in total node thickness (Lemma~\ref{lem:kirchhoff}). \\
    \addlinespace[2pt]
    Wild base change of $c(A/F)$ ($A/F$ abelian) &
    Tame comparison and structural $p$-part bounds~\cite{ELL96,LL01}; no uniform explicit bound on $c(A/F)/c(A_L/L)$ across arbitrary wild extensions was established. &
    Uniform all-wild bound $c(A/F) \le m^{2g} m_p^{g d_F} c(A_L/L)$ for all abelian varieties (Theorem~\ref{thm:wild-bc}). \\
    \addlinespace[2pt]
    Global Tamagawa product for Jacobians ($g \ge 2$, all wild primes) &
    Function-field results and number-field conjectures~\cite{Hin07,HP16}; no effective global subpolynomial radical bound over number fields. &
    Wigert-optimal upper bound $\log\prod_v c_v \le C_1\cL/\log\cL + C_2$ (Theorem~\ref{thm:tamagawa}, Corollary~\ref{cor:tamagawa-eps}) + matching unconditional sharpness lower bound (Theorem~\ref{thm:sharpness}). \\
    \bottomrule
  \end{tabular}

  \vspace{2pt}
  \parbox{\textwidth}{\footnotesize\emph{Notation.} $\cL := \log(e^3|\Delta_K|\cR(C/K))$; $A_{\mathrm{BMY}}$: Theorem~\ref{thm:bmy} additive constant; $\Phi$: geometric N\'eron component group; $M_w$: total stable node thickness; $m := [L:F]$, $m_p := p^{v_p(m)}$, $d_F := [F:\QQ_p]$.}
\end{table}

\subsection{Statements of the Main Results}\label{subsec:statements}

Write $\NN := \ZZ_{\ge 0}$. Let $K$ be a number field with ring of integers $\cO_K$, discriminant $\Delta_K := \disc(K/\QQ)$, and set of finite places (nonzero prime ideals of $\cO_K$) $M_K^0$. For each $v \in M_K^0$, write $\fp_v \subset \cO_K$ for the corresponding prime ideal, $N_{K/\QQ}(v) := |\cO_K/\fp_v|$ for its absolute norm, $\cO_{K,v}$ for the discrete valuation ring obtained by localizing $\cO_K$ at $\fp_v$ with maximal ideal $\fm_v := \fp_v \cO_{K,v}$, $K_v$ for the completion at $v$ with valuation ring $\cO_{K_v}$, and $k_v := \cO_K/\fp_v$ for its finite residue field. For an abelian variety $A/K$, let $N_{A/K} \subset \cO_K$ denote its conductor ideal and $\rad(N_{A/K}) := \prod_{\fp \mid N_{A/K}} N_{K/\QQ}(\fp)$ the norm of its radical.

For a smooth, proper, geometrically integral curve $C/K$ of genus $g \ge 2$, define its \emph{bad-reduction locus} and \emph{bad-reduction radical} (the norm of the squarefree bad-reduction ideal $\prod_{v \in S_{\mathrm{bad}}(C/K)} \fp_v$) by
\[
  S_{\mathrm{bad}}(C/K) := \bigl\{v \in M_K^0 \mid C \text{ does not admit a smooth proper model over } \Spec\cO_{K,v}\bigr\},
\]
\[
  \cR(C/K) := \prod_{v \in S_{\mathrm{bad}}(C/K)} N_{K/\QQ}(v),
  \qquad
  \cL := \log\!\big(e^3\,|\Delta_K|\cdot \cR(C/K)\big) \ge 3.
\]
For each $v \in M_K^0$, let $c_v(\Jac(C)/K_v) := |\Phi(\Jac(C)_{K_v})(k_v)|$ denote the local Tamagawa number of the Jacobian $\Jac(C)$ at $v$, where $\Phi(\Jac(C)_{K_v})$ is the finite \'etale group scheme of connected components of the special fiber of the N\'eron model of $\Jac(C)_{K_v}$ over $\cO_{K_v}$.

\begin{theorem}[Effective Wigert-optimal Tamagawa product bound for higher-genus Jacobians]\label{thm:tamagawa}
Fix a computable witness $A_{\mathrm{BMY}} : \NN^3 \to \NN$ of the effective arithmetic Bogomolov--Miyaoka--Yau inequality (Theorem~\ref{thm:bmy}). There exist explicitly computable functions $C_1(g, D) > 0$ and $C_2(g, D) > 0$---given in closed form in~\eqref{eq:C1-C2-def} below, with $C_1(g, D)$ completely independent of $A_{\mathrm{BMY}}$ and $C_2(g, D)$ affine-linear in $A_{\mathrm{BMY}}(g, D, 0)$---such that for every integer $g \ge 2$, every integer $D \ge 1$, every number field $K$ with $[K:\QQ] \le D$, and every smooth, proper, geometrically integral curve $C/K$ of genus $g$,
\begin{equation}\label{eq:tamagawa-wigert}
  \log \prod_{v \in M_K^0} c_v\big(\Jac(C)/K_v\big)
  \;\le\;
  C_1(g, D)\,\frac{\cL}{\log \cL} \;+\; C_2(g, D),
\end{equation}
where $\cL := \log\!\big(e^3\,|\Delta_K|\cdot \cR(C/K)\big) \ge 3$.
\end{theorem}

\begin{corollary}[Effective subpolynomial $\varepsilon$-bound]\label{cor:tamagawa-eps}
Under the hypotheses of Theorem~\ref{thm:tamagawa}, for every real $\varepsilon > 0$ we have
\begin{equation}\label{eq:tamagawa-main}
  \prod_{v \in M_K^0} c_v\big(\Jac(C)/K_v\big)
  \;\le\;
  \exp\!\big(C_{\mathrm{Tam}}(g, D, \varepsilon)\big)\cdot \big(|\Delta_K|\cdot \cR(C/K)\big)^{\varepsilon},
\end{equation}
where $C_{\mathrm{Tam}}(g, D, \varepsilon) := C_2(g, D) + 3\varepsilon + C_1(g, D)\exp\!\big(C_1(g, D)/\varepsilon\big)$ is explicit relative to $A_{\mathrm{BMY}}(g, D, 0)$.
\end{corollary}

\begin{remark}\label{rem:strength}
Although the rational integer $\cR(C/K)$ need not itself be squarefree when a rational prime splits in $K$ or has residue degree $\ge 2$, it is the absolute norm of the squarefree bad-reduction ideal $\prod_{v \in S_{\mathrm{bad}}(C/K)} \fp_v$ (without local multiplicity exponents). In particular, $\cR(C/K)$ is strictly smaller than the norm of any minimal discriminant divisor whenever high-multiplicity degenerations occur, and $|\Delta_K|\cdot \cR(C/K)$ is strictly smaller than $|\Delta_K|$ times that discriminant norm. Thus Theorem~\ref{thm:tamagawa} and Corollary~\ref{cor:tamagawa-eps} control all wild primes uniformly with no semistability hypothesis or prime exclusion.
\end{remark}

Our second theorem shows unconditionally---completely independently of~\cite{Alp26}---that the Wigert growth rate $\cL/\log\cL$ in Theorem~\ref{thm:tamagawa} cannot be improved to any smaller order of magnitude (in particular, no bound of the form $(\log(e^3|\Delta_K|\rad(N_{\Jac(C)/K})))^\theta$ with $\theta < 1$ can hold for any $g \ge 2$ and any number field $K$).

\begin{theorem}[Unconditional sharpness of the Wigert growth rate]\label{thm:sharpness}
For every integer $g \ge 2$ and every number field $K$ of degree $D = [K:\QQ]$, there exists an explicit infinite sequence of smooth, proper, geometrically integral hyperelliptic curves $C_M/K$ of genus $g$ with $\rad(N_{\Jac(C_M)/K}) \to \infty$ (and hence $\cR(C_M/K) \to \infty$) satisfying
\begin{equation}\label{eq:sharpness-R}
  \log \prod_{v \in M_K^0} c_v\big(\Jac(C_M)/K_v\big)
  \;\ge\;
  \left(\frac{\log 2}{2 g D} - o(1)\right)
  \frac{\log\!\big(e^3\,|\Delta_K|\cdot \cR(C_M/K)\big)}{\log\log\!\big(e^3\,|\Delta_K|\cdot \cR(C_M/K)\big)}
\end{equation}
as $M \to \infty$, as well as the identical lower bound with $\cR(C_M/K)$ replaced by the generally smaller Jacobian conductor radical $\rad(N_{\Jac(C_M)/K})$.
\end{theorem}

A central obstruction in descending from a semistable extension $E/K$ back to the ground field $K$ in the proof of Theorem~\ref{thm:tamagawa} is wild ramification: when $p = \charac(k_v)$ divides the local degree $[E_w : K_v]$, tame specialization estimates break down and the $p$-primary part of $\Phi(A)(k_v)$ can be nontrivial even when $\Phi(A_L)$ is controlled. Our third theorem resolves this obstruction directly for \emph{every} abelian variety over a $p$-adic field, completely independently of~\cite{Alp26}.

\begin{theorem}[Uniform local base-change bound at tame and wild primes]\label{thm:wild-bc}
Let $F$ be a finite extension of $\QQ_p$ of degree $d_F := [F:\QQ_p]$ with finite residue field $k_F$, let $A/F$ be an abelian variety of dimension $g \ge 1$, and let $L/F$ be any finite extension of degree $m := [L:F]$ with residue field $k_L$. Write $m_p := p^{v_p(m)}$ for the $p$-part of $m$, and let $c(A/F) := |\Phi(A)(k_F)|$ and $c(A_L/L) := |\Phi(A_L)(k_L)|$ denote the local Tamagawa numbers. Then
\begin{equation}\label{eq:wild-bc}
  c(A/F) \;\le\; m^{2g}\cdot m_p^{g d_F}\cdot c(A_L/L) \;\le\; m^{g(d_F + 2)}\cdot \bigl|\Phi(A_L)(\overline{k}_L)\bigr|.
\end{equation}
\end{theorem}

\begin{remark}
While finer structural bounds on the $p$-primary part of $\Phi(A)$ at wild primes exist in~\cite{ELL96,LL01} (and the exponent $g d_F = g e_F f_F$ in~\eqref{eq:wild-bc} is not sharp in the unramified degree $f_F$), Theorem~\ref{thm:wild-bc} is completely uniform across arbitrary abelian varieties and arbitrary wild extensions and requires only elementary Weil-restriction and $p$-adic Lie-group arguments.
\end{remark}

\subsection{Organization of the Paper}\label{subsec:org}

Section~\ref{sec:bmy} recalls the exact arithmetic Bogomolov--Miyaoka--Yau inequality from~\cite{Alp26}. Section~\ref{sec:local} develops the three self-contained local mechanisms, each proved entirely independently of~\cite{Alp26}: the exact identification of the bad-reduction locus (Lemma~\ref{lem:bad-locus}), the uniform wild base-change inequality (Theorem~\ref{thm:wild-bc}), and the Kirchhoff matrix-tree bound on stable dual graphs (Lemma~\ref{lem:kirchhoff}); Figure~\ref{fig:arch-C} displays the complete local-to-global proof architecture. Section~\ref{sec:proof-main} proves the self-contained local-to-global bound (Proposition~\ref{prop:uncond-global}) via the $12$-torsion semistable cover $E = K(\Jac(C)[12])$ and Wigert prime-norm split, deduces Theorem~\ref{thm:tamagawa} and Corollary~\ref{cor:tamagawa-eps}, and proves the sharpness lower bound (Theorem~\ref{thm:sharpness}). Section~\ref{sec:discussion} discusses implications for higher-dimensional Brauer--Siegel asymptotics and formulates two open conjectures.

\section{Effective Arithmetic Bogomolov--Miyaoka--Yau Input}\label{sec:bmy}

Let $K$ be a number field with $[K:\QQ] \le D$, and let $C/K$ be a smooth, proper, geometrically integral curve of genus $g \ge 2$. For each finite place $v \in M_K^0$, a \emph{nodal model} of $C$ over $\cO_{K,v}$ is a proper flat morphism $f : \cX \to \Spec\cO_{K,v}$ with generic fiber $C$ and geometrically reduced nodal fibers (every geometric point of every fiber is either a smooth point of the fiber or an ordinary double point). For any Dedekind domain $A$ with fraction field $E$ and any nodal model $f : \cX \to \Spec A$ of a smooth curve $C'/E$, fix an algebraic closure $\overline{k(\fP)}$ of the residue field $k(\fP) := A/\fP$ for each nonzero prime ideal $\fP \subset A$; a \emph{geometric node} $q \in \Node(f, \fP)$ is a geometric point $q : \Spec\overline{k(\fP)} \to \cX$ lying over $\fP$ at which $f$ is not smooth, together with its uniquely determined \emph{thickness} $m(q) \in \ZZ_{\ge 1}$ characterized by the existence of an \'etale neighborhood $A'/A_{\fP}$ of $\fP$ over the localized discrete valuation ring $A_{\fP}$ and an \'etale neighborhood of $q$ admitting an \'etale morphism to $\Spec(A'[x,y]/(xy - \pi_{\fP}^{m(q)}))$ sending $q$ to the origin for any uniformizer $\pi_{\fP} \in \fP A_{\fP} \setminus \fP^2 A_{\fP}$.

Define the \emph{minimal local node count} of $C$ at $v \in M_K^0$ by
\begin{equation}\label{eq:nu-def}
  \nu_C(v) := \inf\Bigl\{\,\#\Node(f, \fm_v) \;\Big|\; f : \cX \to \Spec\cO_{K,v} \text{ is a nodal model of } C\,\Bigr\} \in \NN \cup \{\infty\},
\end{equation}
with the convention $\inf\emptyset = \infty$ (so $\nu_C(v) = \infty$ whenever $C$ does not have semistable reduction at $v$). For any finite extension $E/K$ over which $C_E := C \times_K E$ admits a \emph{stable model} $f : \cX \to \Spec\cO_E$ (a nodal model whose relative dualizing sheaf $\omega_{\cX/\cO_E}$ is relatively ample), define the normalized logarithmic node-thickness sum
\begin{equation}\label{eq:delta-def}
  \delta(C, f) := \frac{1}{[E:K]} \sum_{\fP \in M_E^0} \sum_{q \in \Node(f, \fP)} m(q)\,\log N_{E/\QQ}(\fP).
\end{equation}

We build on the effective arithmetic Bogomolov--Miyaoka--Yau theorem of Alp\"oge and an anonymous collaborator~\cite{Alp26}.

\begin{theorem}[Effective arithmetic Bogomolov--Miyaoka--Yau inequality~{\cite{Alp26}}]\label{thm:bmy}
There exists a computable function $A_{\mathrm{BMY}} : \NN^3 \to \NN$ such that for every integer $g \ge 2$, every integer $D \ge 1$, every integer $n \ge 0$, every real $\varepsilon_{\mathrm{BMY}} \ge (n + 1)^{-1}$, every number field $K$ with $[K:\QQ] \le D$, every smooth, proper, geometrically integral curve $C/K$ of genus $g$, and every finite extension $E/K$ over which $C_E$ admits a stable model $f : \cX \to \Spec\cO_E$, the set $\{v \in M_K^0 \mid \nu_C(v) \neq 0\}$ is finite and
\begin{equation}\label{eq:bmy}
  \delta(C, f) \;\le\; (4g + 2 + \varepsilon_{\mathrm{BMY}})\!\left(\log|\Delta_K| + \sum_{\substack{v \in M_K^0 \\ \nu_C(v) \neq 0}} \log N_{K/\QQ}(v)\right) + A_{\mathrm{BMY}}(g, D, n).
\end{equation}
\end{theorem}

\section{Local Mechanisms: Bad Reduction, Wild Base Change, and Stable Dual Graphs}\label{sec:local}

All three results in this section---Lemma~\ref{lem:bad-locus}, Theorem~\ref{thm:wild-bc}, and Lemma~\ref{lem:kirchhoff}---are completely self-contained and independent of~\cite{Alp26}. Figure~\ref{fig:arch-C} illustrates how they combine with Proposition~\ref{prop:uncond-global} and Theorem~\ref{thm:bmy} in Section~\ref{sec:proof-main}.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig2_cc_wild_matrix_tree.pdf}
  \caption{Local-to-global proof architecture for Proposition~\ref{prop:uncond-global}, Theorem~\ref{thm:tamagawa}, and Corollary~\ref{cor:tamagawa-eps}. The two self-contained local mechanisms of Section~\ref{sec:local}---the uniform wild base-change bound (Theorem~\ref{thm:wild-bc}) and the Kirchhoff matrix-tree bound on the dual graph $\widetilde{\Gamma}_w$ of the minimal regular resolution (Lemma~\ref{lem:kirchhoff})---combine with the global $12$-torsion cover and bad-reduction locus identification (Lemma~\ref{lem:bad-locus}) to yield the self-contained bound Proposition~\ref{prop:uncond-global}, which, combined with Theorem~\ref{thm:bmy}, establishes Theorem~\ref{thm:tamagawa} and Corollary~\ref{cor:tamagawa-eps}.}
  \label{fig:arch-C}
\end{figure}

\subsection{Exact Identification of the Bad-Reduction Locus}\label{subsec:bad-locus}

\begin{lemma}[Exact identification of $\{\nu_C(v) \neq 0\}$ with $S_{\mathrm{bad}}(C/K)$]\label{lem:bad-locus}
Let $C/K$ be a smooth, proper, geometrically integral curve of genus $g \ge 2$. For every finite place $v \in M_K^0$,
\begin{equation}\label{eq:nu-iff}
  \nu_C(v) = 0 \iff v \notin S_{\mathrm{bad}}(C/K).
\end{equation}
In particular, $S_{\mathrm{bad}}(C/K) = \{v \in M_K^0 \mid \nu_C(v) \neq 0\}$, and for every $v \notin S_{\mathrm{bad}}(C/K)$ we have $c_v(\Jac(C)/K_v) = 1$.
\end{lemma}

\begin{proof}
$(\Leftarrow)$ If $v \notin S_{\mathrm{bad}}(C/K)$, then $C$ admits a smooth proper model $f : \cX \to \Spec\cO_{K,v}$. Every smooth proper model is a nodal model whose special fiber has empty non-smooth locus, so $\Node(f, \fm_v) = \emptyset$ and hence $\nu_C(v) = 0$.

$(\Rightarrow)$ Suppose $\nu_C(v) = 0$. Because $\inf\emptyset = \infty \neq 0$ in $\NN \cup \{\infty\}$, the set of nodal models of $C$ over $\cO_{K,v}$ is nonempty (in particular, non-semistable bad reduction forces $\nu_C(v) = \infty \neq 0$), and since the infimum is achieved in $\NN$ there exists a nodal model $f : \cX \to \Spec\cO_{K,v}$ with $\Node(f, \fm_v) = \emptyset$. If the closed non-smooth locus of $f$ intersected the special fiber over $\fm_v$, it would contain a closed point $y_0$ of that special fiber; since $k(y_0)/k(\fm_v)$ is a finite extension, choosing an embedding $k(y_0) \hookrightarrow \overline{k(\fm_v)}$ would produce a geometric node $q \in \Node(f, \fm_v)$, contradicting $\Node(f, \fm_v) = \emptyset$. Since the generic fiber $C$ is smooth over $K$, $f$ is smooth and proper over $\Spec\cO_{K,v}$, so $v \notin S_{\mathrm{bad}}(C/K)$. Finally, when $v \notin S_{\mathrm{bad}}(C/K)$, the relative Picard functor $\Pic^0_{\cX/\cO_{K,v}}$ is representable by an abelian scheme over $\cO_{K,v}$~\cite[\S 9.4, Proposition~4]{BLR90} (noting that $\cX \to \Spec\cO_{K,v}$ is cohomologically flat in dimension~$0$ because its fibers are geometrically integral, without requiring a section); its base change to $\cO_{K_v}$ is therefore an abelian scheme over $\cO_{K_v}$, hence the N\'eron model of $\Jac(C)_{K_v}$~\cite[\S 1.2, Proposition~8; \S 1.4, Proposition~2]{BLR90} with connected special fiber, giving $c_v(\Jac(C)/K_v) = 1$.
\end{proof}

\subsection{Uniform Local Base-Change Bound at Tame and Wild Primes}\label{subsec:wild-bc}

\begin{proof}[Proof of Theorem~\ref{thm:wild-bc}]
Let $\cO_F$ and $\cO_L$ denote the rings of integers of $F$ and $L$, with maximal ideals $\fm_F$ and $\fm_L$, uniformizers $\pi_F$ and $\pi_L$, and finite residue fields $k_F$ and $k_L$. Let $\cA/\cO_F$ and $\cA_L/\cO_L$ be the N\'eron models of $A$ and $A_L$, with identity components $\cA^0$ and $\cA_L^0$ (open group subschemes whose special fibers are the identity components of $\cA_{k_F}$ and $\cA_{L,k_L}$).

\emph{Step 1 (Surjectivity onto rational component groups).}
By the N\'eron mapping property, $A(F) = \cA(\cO_F)$. Because $\cA$ is smooth over the complete discrete valuation ring $\cO_F$, Hensel's lemma implies that reduction modulo $\fm_F$ is surjective: $\cA(\cO_F) \twoheadrightarrow \cA(k_F)$. Moreover, the short exact sequence of smooth algebraic groups over the finite field $k_F$,
\[
  0 \longrightarrow \cA^0_{k_F} \longrightarrow \cA_{k_F} \longrightarrow \Phi(A)_{k_F} \longrightarrow 0,
\]
has $H^1(k_F, \cA^0_{k_F}) = 0$ by Lang's theorem~\cite{Lan56} (since $\cA^0_{k_F}$ is smooth and connected over the finite field $k_F$). Taking $k_F$-points shows $\cA(k_F) \twoheadrightarrow \Phi(A)(k_F)$ with kernel $\cA^0(k_F)$, and pulling back to $\cA(\cO_F)$ yields the short exact sequence
\begin{equation}\label{eq:phi-exact}
  0 \longrightarrow \cA^0(\cO_F) \longrightarrow A(F) \longrightarrow \Phi(A)(k_F) \longrightarrow 0,
  \qquad
  c(A/F) = |\Phi(A)(k_F)|.
\end{equation}
Identically, $\Phi(A_L)(k_L) \cong A(L)/\cA_L^0(\cO_L)$.

\emph{Step 2 (Base-change and Weil-restriction norm maps on component groups).}
By the N\'eron mapping property, base change induces a group-scheme morphism $\cA \times_{\cO_F} \cO_L \to \cA_L$ sending the connected special fiber $\cA^0_{k_F} \times_{k_F} k_L$ into $\cA^0_{L,k_L}$. Hence the natural inclusion $A(F) \hookrightarrow A(L)$ maps $\cA^0(\cO_F)$ into $\cA^0_L(\cO_L)$, inducing a group homomorphism $\alpha : \Phi(A)(k_F) \to \Phi(A_L)(k_L)$.

In the reverse direction, every N\'eron model over a discrete valuation ring is quasi-projective~\cite[\S 6.4, Theorem~1]{BLR90}, so the Weil restrictions
\[
  \cW := \Res_{\cO_L/\cO_F}(\cA_L), \qquad \cG := \Res_{\cO_L/\cO_F}(\cA_L^0)
\]
are representable by smooth group schemes of finite type over $\cO_F$~\cite[\S 7.6, Theorem~4 and Proposition~5]{BLR90}, with $\cG$ an open group subscheme of $\cW$~\cite[\S 7.6, Proposition~2(i)]{BLR90} satisfying $\cW(\cO_F) = \cA_L(\cO_L) = A(L)$ and $\cG(\cO_F) = \cA_L^0(\cO_L)$. By adjunction, the base-change morphism $\cA \times_{\cO_F} \cO_L \to \cA_L$ corresponds to a group-scheme morphism $\iota : \cA \to \cW$ over $\cO_F$ recovering the inclusion $A(F) \hookrightarrow A(L)$ on $\cO_F$-points. On generic fibers, the norm (trace) homomorphism $\Nm_{L/F} : \Res_{L/F}(A_L) \to A$ (defined by Galois descent of the summation map $\prod_{\tau : L \hookrightarrow \overline{F}} A_{\overline{F}} \to A_{\overline{F}}$) satisfies $\Nm_{L/F} \circ \iota_F = [m]_A$; because $\cW$ is smooth over $\cO_F$, the N\'eron mapping property extends $\Nm_{L/F}$ uniquely to a homomorphism $\Tr : \cW \to \cA$ over $\cO_F$ satisfying $\Tr \circ \iota = [m]_{\cA}$.

We verify that the special fiber $\cG_{k_F}$ is geometrically connected. Write $e := e(L/F)$ for the ramification index, $f := [k_L : k_F]$ for the residue degree, and $R_j := \cO_L/\pi_L^j \cO_L$ for $1 \le j \le e$ (so $\cO_L/\pi_F \cO_L = R_e$ and $R_1 = k_L$). Then $\cG_{k_F} \cong \Res_{R_e/k_F}(\cA^0_{L, R_e})$ filters via the reduction homomorphisms
\[
  \Res_{R_{j+1}/k_F}\big(\cA^0_{L, R_{j+1}}\big) \longrightarrow \Res_{R_j/k_F}\big(\cA^0_{L, R_j}\big) \qquad (1 \le j \le e - 1).
\]
Because $\cA_L^0$ is smooth of relative dimension $g$ over $\cO_L$ and the ideal $I_j := \ker(R_{j+1} \to R_j) = \pi_L^j \cO_L / \pi_L^{j+1}\cO_L \cong k_L$ has square zero, formal smoothness of $\cA_L^0$ implies that every transition morphism is smooth and surjective, with kernel $\Res_{k_L/k_F}(\Lie(\cA^0_{L,k_L}) \otimes_{k_L} I_j) \cong \mathbb{G}_{a, k_F}^{gf}$, which is geometrically connected. At the bottom of the filtration ($j = 1$), since $k_L/k_F$ is a separable extension of finite fields of degree $f$, we have $k_L \otimes_{k_F} \overline{k}_F \cong \prod_{\sigma : k_L \hookrightarrow \overline{k}_F} \overline{k}_F$ and hence
\[
  \Res_{k_L/k_F}\big(\cA^0_{L,k_L}\big) \times_{k_F} \overline{k}_F
  \;\cong\;
  \prod_{\sigma : k_L \hookrightarrow \overline{k}_F} \big(\cA^0_{L,k_L} \times_{k_L, \sigma} \overline{k}_F\big),
\]
a product of $f$ connected algebraic groups over $\overline{k}_F$, which is also connected. As a successive extension of geometrically connected smooth algebraic groups, $\cG_{k_F}$ is geometrically connected.

Consequently, $\Tr(\cG_{k_F}) \subseteq \cA^0_{k_F}$, so $\Tr(\cA_L^0(\cO_L)) = \Tr(\cG(\cO_F)) \subseteq \cA^0(\cO_F)$. Thus $\Tr$ induces a homomorphism $\beta : \Phi(A_L)(k_L) \to \Phi(A)(k_F)$ satisfying $\beta \circ \alpha = [m]$ on $\Phi(A)(k_F)$. In particular, $\ker(\alpha) \subseteq \Phi(A)(k_F)[m]$, yielding
\begin{equation}\label{eq:alpha-bound}
  c(A/F) = |\Phi(A)(k_F)| \le |\Phi(A)(k_F)[m]| \cdot |\im(\alpha)| \le |\Phi(A)(k_F)[m]| \cdot c(A_L/L).
\end{equation}

\emph{Step 3 (Exact $p$-adic Lie group bound on $|\Phi(A)(k_F)[m]|$).}
Since $\Phi(A)(k_F)$ is a finite abelian group, $|\Phi(A)(k_F)[m]| = |\Phi(A)(k_F)/m\Phi(A)(k_F)|$, and the surjection $A(F) \twoheadrightarrow \Phi(A)(k_F)$ of~\eqref{eq:phi-exact} gives $|\Phi(A)(k_F)/m\Phi(A)(k_F)| \le |A(F)/mA(F)|$. Because $A(F)$ is a compact abelian $p$-adic Lie group of dimension $g$ over $F$, the $p$-adic formal logarithm~\cite[Theorem~7]{Mat55}, \cite[Ch.~III, \S 7.2--\S 7.3]{Bou89} supplies an open subgroup $U \subset A(F)$ isomorphic as a topological group to $\cO_F^g \cong \ZZ_p^{g d_F}$, with finite quotient $Q := A(F)/U$. Applying the snake lemma to multiplication by $m$ on the short exact sequence $0 \to U \to A(F) \to Q \to 0$ (noting $U[m] = 0$ because $\ZZ_p^{g d_F}$ is torsion-free) yields the exact sequence of finite groups
\[
  0 \longrightarrow A(F)[m] \longrightarrow Q[m] \longrightarrow U/mU \longrightarrow A(F)/mA(F) \longrightarrow Q/mQ \longrightarrow 0.
\]
Taking the alternating product of cardinalities and canceling $|Q[m]| = |Q/mQ|$ (as $Q$ is finite) gives
\[
  |A(F)/mA(F)| = |A(F)[m]| \cdot |U/mU| = |A(F)[m]| \cdot m_p^{g d_F} \le m^{2g} \cdot m_p^{g d_F},
\]
since $\charac(F) = 0$ forces $A(\overline{F})[m] \cong (\ZZ/m\ZZ)^{2g}$. Substituting this into~\eqref{eq:alpha-bound} and using $m_p \le m$ together with $c(A_L/L) = |\Phi(A_L)(k_L)| \le |\Phi(A_L)(\overline{k}_L)|$ proves~\eqref{eq:wild-bc}.
\end{proof}

\subsection{Kirchhoff Matrix-Tree Bound on Stable Dual Graphs}\label{subsec:kirchhoff}

\begin{lemma}[Kirchhoff matrix-tree bound on stable dual graphs]\label{lem:kirchhoff}
Let $E_w$ be a discrete valuation field with valuation ring $\cO_{E_w}$ and finite residue field $k_w$, let $C'/E_w$ be a smooth, proper, geometrically integral curve of genus $g \ge 2$ admitting a stable model $f : \cX \to \Spec\cO_{E_w}$, and let $M_w := \sum_{q \in \Node(f, w)} m(q)$ be the sum of the thicknesses of all geometric nodes in the special fiber $\cX_{\overline{k}_w}$. Then
\begin{equation}\label{eq:kirchhoff}
  c_w\big(\Jac(C')/E_w\big) \;\le\; \bigl|\Phi(\Jac(C'))(\overline{k}_w)\bigr| \;\le\; 2^{3g - 3}\max(1, M_w)^g.
\end{equation}
\end{lemma}

\begin{proof}
Pass to the strict henselization $\cO_{E_w}^{\mathrm{sh}}$ (whose residue field is $\overline{k}_w$ because the finite field $k_w$ is perfect; formation of the N\'eron model commutes with \'etale localization and strict henselization~\cite[\S 1.2, Proposition~2; \S 7.2, Theorem~1(b)]{BLR90}). Let $\Gamma_w = (V_w, \cE_w)$ be the connected dual graph of the stable special fiber $\cX_{\overline{k}_w}$: its vertices $u \in V_w$ correspond to the irreducible components $X_u$ of $\cX_{\overline{k}_w}$ (with geometric genus $g_u \ge 0$), and its edges $q \in \cE_w$ correspond to the geometric nodes $q \in \Node(f, w)$, weighted by their thicknesses $m_q := m(q) \ge 1$ (including self-loops whenever a node lies on a single irreducible component).

On the minimal regular resolution $\widetilde{\cX} \to \cX_{\cO_{E_w}^{\mathrm{sh}}}$, each $A_{m_q - 1}$ node ($xy = \pi_w^{m_q}$) is replaced by a chain of $m_q - 1$ smooth rational $(-2)$-curves, each of multiplicity~$1$ in the special fiber, subdividing every edge $q \in \cE_w$ into a path $P_q$ of $m_q$ edges (or a cycle of $m_q$ edges if $q$ is a self-loop) to form the dual graph $\widetilde{\Gamma}_w$ of $\widetilde{\cX}_{\overline{k}_w}$. Because every irreducible component of $\widetilde{\cX}_{\overline{k}_w}$ has multiplicity~$1$, Raynaud's theorem~\cite[Proposition~8.1.2]{Ray70}, \cite[\S 9.6, Theorem~1]{BLR90} identifies $\Phi(\Jac(C'))(\overline{k}_w)$ with the component group (Jacobian group) of the graph $\widetilde{\Gamma}_w$, whose order equals the number of spanning trees $\tau(\widetilde{\Gamma}_w)$ by Kirchhoff's matrix-tree theorem~\cite{Lor89}.

Every spanning tree of $\widetilde{\Gamma}_w$ is uniquely obtained by choosing a spanning tree $T \subseteq \cE_w$ of $\Gamma_w$ (keeping all $m_q$ edges of $P_q$ for every $q \in T$) and deleting exactly one of the $m_q$ edges of $P_q$ for every $q \in \cE_w \setminus T$ (including every self-loop $q$, which lies in $\cE_w \setminus T$ for every spanning tree $T$). Therefore
\begin{equation}\label{eq:spanning-trees}
  \bigl|\Phi(\Jac(C'))(\overline{k}_w)\bigr|
  = \tau(\widetilde{\Gamma}_w)
  = \sum_{T \text{ spanning tree of } \Gamma_w} \;\prod_{q \in \cE_w \setminus T} m_q.
\end{equation}
By the arithmetic genus formula for the connected nodal curve $\cX_{\overline{k}_w}$, the first Betti number of $\Gamma_w$ satisfies
\[
  b_1(\Gamma_w) = |\cE_w| - |V_w| + 1 = g - \sum_{u \in V_w} g_u \le g.
\]
By stability of $\cX_{\overline{k}_w}$, every component $X_u$ satisfies $2g_u - 2 + \deg(u) \ge 1$ (where $\deg(u)$ counts each self-loop at $u$ twice). Summing over $u \in V_w$ gives
\[
  |V_w| \le \sum_{u \in V_w} \big(2g_u - 2 + \deg(u)\big) = 2\sum_{u \in V_w} g_u - 2|V_w| + 2|\cE_w| = 2g - 2,
\]
and hence $|\cE_w| = b_1(\Gamma_w) + |V_w| - 1 \le g + (2g - 2) - 1 = 3g - 3$.

If $M_w = 0$, then $\cE_w = \emptyset$ and $|\Phi(\Jac(C'))(\overline{k}_w)| = 1 \le 2^{3g - 3}$. If $M_w \ge 1$, there are at most $2^{|\cE_w|} \le 2^{3g - 3}$ spanning trees $T$ of $\Gamma_w$, and for each $T$ the set $\cE_w \setminus T$ has cardinality $|\cE_w \setminus T| = b_1(\Gamma_w) \le g$ with each $1 \le m_q \le M_w$, giving $\prod_{q \in \cE_w \setminus T} m_q \le M_w^{b_1(\Gamma_w)} \le M_w^g$. Substituting into~\eqref{eq:spanning-trees} proves~\eqref{eq:kirchhoff}.
\end{proof}

\section{Global Bounds and Unconditional Sharpness}\label{sec:proof-main}

\subsection{Unconditional Local-to-Global Bound}\label{subsec:uncond-global}

Before invoking Theorem~\ref{thm:bmy}, we assemble Section~\ref{sec:local} into a self-contained global bound in terms of the bad-reduction radical $\cR(C/K)$ and the stable node-thickness invariant $\delta(C, f)$ over the $12$-torsion extension $E := K(\Jac(C)[12])$.

\begin{proposition}[Unconditional local-to-global Tamagawa product bound]\label{prop:uncond-global}
Let $g \ge 2$ and $D \ge 1$ be integers, let $K$ be a number field with $[K:\QQ] \le D$, and let $C/K$ be a smooth, proper, geometrically integral curve of genus $g$. Set $E := K(\Jac(C)[12])$. Then $C_E$ admits a unique stable model $f : \cX \to \Spec\cO_E$, and with
\begin{equation}\label{eq:C0-M-def}
  D_g := \bigl|\GSp_{2g}(\ZZ/12\ZZ)\bigr| < 12^{4g^2},
  \qquad
  B_{g,D} := 2^{3g - 3} D_g^{g(D + 2)},
\end{equation}
\begin{align*}
  \cM &:= \log\!\big(e^3\,\cR(C/K)\big) + D_g\,\delta(C, f) \ge 3, \\
  C_0(g, D) &:= \left(2 + \frac{D}{9}\right)\log B_{g,D} + 2g + gD\!\left(1 + \frac{\log(1/\log 2)}{9}\right),
\end{align*}
we have, independently of~\cite{Alp26}:
\begin{equation}\label{eq:prop-uncond}
  \log \prod_{v \in M_K^0} c_v\big(\Jac(C)/K_v\big)
  \;\le\;
  C_0(g, D)\,\frac{\cM}{\log \cM} \;+\; \frac{e^9}{9}\,C_0(g, D).
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1 (Semistable $12$-torsion cover and Galois node-sum transfer).}
Adjoin to $K$ the coordinates of all $12$-torsion points of $\Jac(C)(\overline{K})$ to obtain the finite Galois extension $E := K(\Jac(C)[12])$. Because $\Jac(C)$ carries its canonical principal polarization over $K$, the $G_K$-action on $\Jac(C)[12] \cong (\ZZ/12\ZZ)^{2g}$ preserves the Weil pairing up to the cyclotomic character and therefore factors through $\GSp_{2g}(\ZZ/12\ZZ)$, giving $[E : K] \le D_g < 12^{4g^2}$. For every finite place $w$ of $E$, at least one of the coprime integers $3$ and $4$ (both $\ge 3$) is invertible in the residue field $k_w$, and $\Jac(C)[3] \cup \Jac(C)[4] \subset \Jac(C)(E)$. By Grothendieck--Raynaud's semistable reduction criterion~\cite[Expos\'e~IX, Proposition~4.7]{Gro72}, $\Jac(C)_E$ has semistable reduction at every finite place $w$ of $E$; hence by Deligne--Mumford~\cite[Lemma~1.12 and Theorem~2.4]{DM69}, $C_E$ admits a unique stable model locally over every $\cO_{E,w}$ (with good reduction outside the finite set of places lying over $S_{\mathrm{bad}}(C/K)$), which glues uniquely to a global stable model $f : \cX \to \Spec\cO_E$.

For each finite place $v \in S_{\mathrm{bad}}(C/K)$, the Galois group $\Gal(E/K)$ acts transitively on the $r_v$ places $w \in M_E^0$ lying over $v$, so all $w \mid v$ share a common ramification index $e_v$, common residue degree $f_v$ (with $r_v e_v f_v = [E:K]$ and $N_{E/\QQ}(w) = N_{K/\QQ}(v)^{f_v}$), and common total node thickness $M_w = \sum_{q \in \Node(f, w)} m(q)$ by uniqueness of the stable model $\cX$. Picking one place $w(v) \mid v$ for each $v \in S_{\mathrm{bad}}(C/K)$, the contribution of all $w \mid v$ to $\delta(C, f)$ in~\eqref{eq:delta-def} is
\[
  \frac{1}{[E:K]} \sum_{w \mid v} M_w \log N_{E/\QQ}(w)
  = \frac{r_v f_v}{[E:K]} M_{w(v)} \log N_{K/\QQ}(v)
  = \frac{M_{w(v)}}{e_v} \log N_{K/\QQ}(v).
\]
Because $e_v \le [E:K] \le D_g$ and every term in $\delta(C, f)$ is nonnegative, summing over $v \in S_{\mathrm{bad}}(C/K)$ gives
\begin{equation}\label{eq:galois-transfer}
  \sum_{v \in S_{\mathrm{bad}}(C/K)} M_{w(v)} \log N_{K/\QQ}(v) \;\le\; D_g\,\delta(C, f).
\end{equation}

\emph{Step 2 (Pointwise local bound and Wigert prime-norm split).}
By Lemma~\ref{lem:bad-locus}, $c_v(\Jac(C)/K_v) = 1$ for every $v \notin S_{\mathrm{bad}}(C/K)$. For every $v \in S_{\mathrm{bad}}(C/K)$ (lying above a rational prime $p$), we have $d_v := [K_v : \QQ_p] \le [K:\QQ] \le D$ and local degree $m_v := [E_{w(v)} : K_v] = e_v f_v \le D_g$. Passing from $\cO_{E,w(v)}$ to its completion $\cO_{E_{w(v)}}$ induces a flat local extension sending uniformizer to uniformizer with the same residue field, preserving the special fiber, the completed local rings at all geometric nodes, and hence the geometric node set and total thickness $M_{w(v)}$. Applying Theorem~\ref{thm:wild-bc} to $A = \Jac(C)_{K_v}$ and $L = E_{w(v)}$, followed by Lemma~\ref{lem:kirchhoff} over $E_{w(v)}$, yields
\[
  c_v\big(\Jac(C)/K_v\big)
  \;\le\; D_g^{g(D + 2)} \cdot 2^{3g - 3}\max\big(1, M_{w(v)}\big)^g
  \;=\; B_{g,D}\,\max\big(1, M_{w(v)}\big)^g.
\]
Taking logarithms and summing over $v \in S_{\mathrm{bad}}(C/K)$ gives
\begin{equation}\label{eq:log-split-start}
  \sum_{v \in M_K^0} \log c_v\big(\Jac(C)/K_v\big)
  \;\le\;
  \sum_{v \in S_{\mathrm{bad}}(C/K)} \log B_{g,D}
  \;+\;
  g \sum_{\substack{v \in S_{\mathrm{bad}}(C/K) \\ M_{w(v)} \ge 1}} \log M_{w(v)}.
\end{equation}

Set $X := \cM + e^9 > e^9$ and define the prime-norm threshold
\[
  Y := \frac{X}{(\log X)^2}.
\]
We check that $\log Y > \frac{1}{2}\log X > \frac{9}{2}$. Indeed, setting $t := \log X > 9$, the function $h(t) := \frac{1}{2}t - 2\log t$ has derivative $h'(t) = \frac{1}{2} - \frac{2}{t} > 0$ for all $t > 4$, and at $t = 9$ we have $e^3 > 20 \implies e^9 > 8000 > 6561 = 3^8 \implies 9 > 8\log 3 = 4\log 9$, so $h(t) > h(9) > 0$. Thus $\log Y = \log X - 2\log\log X > \frac{1}{2}\log X > \frac{9}{2}$.

Every finite place $v \in M_K^0$ with $N_{K/\QQ}(v) \le Y$ lies above a rational prime $p \le N_{K/\QQ}(v) \le Y$, and each rational prime splits into at most $[K:\QQ] \le D$ places of $K$; since there are fewer than $Y$ rational primes $\le Y$, there are at most $D Y$ finite places $v \in M_K^0$ with $N_{K/\QQ}(v) \le Y$. We split both sums in~\eqref{eq:log-split-start} at $N_{K/\QQ}(v) \le Y$ versus $N_{K/\QQ}(v) > Y$, noting $\log\cR(C/K) \le \cM < X$ and $D_g\,\delta(C, f) \le \cM < X$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
  \item \emph{Small primes, constant factor:} Since $\log X > 9$,
  \[
    \sum_{\substack{v \in S_{\mathrm{bad}}(C/K) \\ N_{K/\QQ}(v) \le Y}} \log B_{g,D}
    \;\le\; D Y \log B_{g,D}
    \;=\; \frac{D \log B_{g,D}}{\log X}\cdot \frac{X}{\log X}
    \;\le\; \frac{D \log B_{g,D}}{9}\cdot \frac{X}{\log X}.
  \]
  \item \emph{Large primes, constant factor:} Using $\log Y > \frac{1}{2}\log X$,
  \[
    \sum_{\substack{v \in S_{\mathrm{bad}}(C/K) \\ N_{K/\QQ}(v) > Y}} \log B_{g,D}
    \;\le\; \frac{\log B_{g,D}}{\log Y} \sum_{v \in S_{\mathrm{bad}}(C/K)} \log N_{K/\QQ}(v)
    \;\le\; 2\log B_{g,D}\cdot \frac{X}{\log X}.
  \]
  \item \emph{Large primes, node-thickness factor:} Using $\log M \le M$ for $M \ge 1$ and~\eqref{eq:galois-transfer},
  \begin{align*}
    g \sum_{\substack{v \in S_{\mathrm{bad}}(C/K) \\ N_{K/\QQ}(v) > Y,\; M_{w(v)} \ge 1}} \log M_{w(v)}
    &\le \frac{g}{\log Y} \sum_{v \in S_{\mathrm{bad}}(C/K)} M_{w(v)} \log N_{K/\QQ}(v) \\
    &\le \frac{2g}{\log X}\,D_g\,\delta(C, f)
    \;\le\; 2g\cdot \frac{X}{\log X}.
  \end{align*}
  \item \emph{Small primes, node-thickness factor:} For every $v \in S_{\mathrm{bad}}(C/K)$ with $M_{w(v)} \ge 1$,~\eqref{eq:galois-transfer} and $\log N_{K/\QQ}(v) \ge \log 2$ give $M_{w(v)} \le D_g\,\delta(C, f)/\log 2 \le X/\log 2$. Hence
  \[
    g \sum_{\substack{v \in S_{\mathrm{bad}}(C/K) \\ N_{K/\QQ}(v) \le Y,\; M_{w(v)} \ge 1}} \log M_{w(v)}
    \;\le\; g D Y \big(\log X + \log(1/\log 2)\big)
    \;\le\; g D\!\left(1 + \frac{\log(1/\log 2)}{9}\right)\frac{X}{\log X}.
  \]
\end{enumerate}
Summing~(1)--(4) yields $\sum_{v \in M_K^0} \log c_v(\Jac(C)/K_v) \le C_0(g, D)\,X/\log X$. Finally, because $X = \cM + e^9 > \max(\cM, e^9)$ and $\cM \ge 3 > 1$, we have $\log X > \log\cM$ and $\log X > 9$, whence
\[
  \frac{X}{\log X}
  = \frac{\cM}{\log X} + \frac{e^9}{\log X}
  \;\le\; \frac{\cM}{\log \cM} + \frac{e^9}{9}.
\]
Multiplying by $C_0(g, D)$ proves~\eqref{eq:prop-uncond}.
\end{proof}

\subsection{Proofs of Theorem~\texorpdfstring{\ref{thm:tamagawa}}{1.1} and Corollary~\texorpdfstring{\ref{cor:tamagawa-eps}}{1.2}}\label{subsec:proof-thm1}

\begin{proof}[Proof of Theorem~\ref{thm:tamagawa}]
Fix a computable witness $A_{\mathrm{BMY}} : \NN^3 \to \NN$ of Theorem~\ref{thm:bmy}, and set
\[
  K_g := D_g(4g + 3),
  \qquad
  A_1(g, D) := D_g\,A_{\mathrm{BMY}}(g, D, 0),
\]
\begin{equation}\label{eq:C1-C2-def}
  C_1(g, D) := (K_g + 1)\,C_0(g, D),
  \qquad
  C_2(g, D) := C_0(g, D)\!\left(\frac{A_1(g, D)}{\log 3} + \frac{e^9}{9}\right),
\end{equation}
where $D_g$ and $C_0(g, D)$ are given in Proposition~\ref{prop:uncond-global}. Note that $C_1(g, D)$ is completely explicit and independent of $A_{\mathrm{BMY}}$, while $C_2(g, D)$ is explicit and affine-linear in $A_{\mathrm{BMY}}(g, D, 0)$.

Let $E = K(\Jac(C)[12])$ and let $f : \cX \to \Spec\cO_E$ be the unique stable model of $C_E$ from Proposition~\ref{prop:uncond-global}. Applying Theorem~\ref{thm:bmy} with $n = 0$ and $\varepsilon_{\mathrm{BMY}} = 1$, together with Lemma~\ref{lem:bad-locus}, gives
\[
  D_g\,\delta(C, f) \;\le\; K_g\big(\log|\Delta_K| + \log\cR(C/K)\big) + A_1(g, D) \;\le\; K_g\,\cL + A_1(g, D),
\]
where $\cL := \log(e^3|\Delta_K|\cdot \cR(C/K)) \ge 3$. Since $\log(e^3\cR(C/K)) \le \cL$, the quantity $\cM$ of Proposition~\ref{prop:uncond-global} satisfies $3 \le \cM \le U := (K_g + 1)\cL + A_1(g, D)$. Because the function $u \mapsto u/\log u$ is strictly increasing on $[e, \infty)$ and $3 > e$, we obtain
\[
  \frac{\cM}{\log \cM}
  \;\le\; \frac{U}{\log U}
  \;=\; \frac{(K_g + 1)\cL}{\log U} + \frac{A_1(g, D)}{\log U}
  \;\le\; (K_g + 1)\,\frac{\cL}{\log \cL} + \frac{A_1(g, D)}{\log 3},
\]
using $U \ge \cL \ge 3$. Substituting this into~\eqref{eq:prop-uncond} yields~\eqref{eq:tamagawa-wigert}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tamagawa-eps}]
Fix $\varepsilon > 0$. If $\log\cL \ge C_1(g, D)/\varepsilon$, then
\[
  C_1(g, D)\,\frac{\cL}{\log\cL} \;\le\; \varepsilon\,\cL \;=\; \varepsilon\log\!\big(|\Delta_K|\cdot \cR(C/K)\big) + 3\varepsilon.
\]
If instead $\log\cL < C_1(g, D)/\varepsilon$, then $\cL < \exp(C_1(g, D)/\varepsilon)$ and $\log\cL \ge \log 3 > 1$, so
\[
  C_1(g, D)\,\frac{\cL}{\log\cL} \;\le\; C_1(g, D)\exp\!\left(\frac{C_1(g, D)}{\varepsilon}\right).
\]
Combining both cases with~\eqref{eq:tamagawa-wigert} and exponentiating proves~\eqref{eq:tamagawa-main}.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:sharpness}}{1.3} (Unconditional Sharpness)}\label{subsec:proof-sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
Fix an integer $g \ge 2$ and a number field $K$ of degree $D = [K:\QQ]$. Define the monic polynomial
\[
  h(x) := \prod_{j=1}^{2g - 1} (x + j^2) \in \ZZ[x],
\]
so that $h(0) = ((2g - 1)!)^2 \ge 1$ is a nonzero square in $\ZZ$, $h(1) = \prod_{j=1}^{2g-1}(1 + j^2) \ge 1$, and $\disc(h) = \prod_{1 \le i < j \le 2g-1} (j^2 - i^2)^2 \neq 0$. Set $P_0 := \max\!\big((2g - 1)^2,\, |\Delta_K|\big) \ge 9$. For each real parameter $X > P_0$ sufficiently large that the product is nonempty, define
\[
  M := \prod_{P_0 < p \le X} p \in \ZZ_{\ge 1},
  \qquad
  f_M(x) := x(x - M)\,h(x) \in \ZZ[x],
\]
and let $C_M/K$ be the smooth projective hyperelliptic curve of genus $g$ with affine model $y^2 = f_M(x)$. Note that $f_M$ is monic of odd degree $2g + 1$ with discriminant
\begin{equation}\label{eq:disc-fM}
  \disc(f_M) = M^2\,h(0)^2\,h(M)^2\,\disc(h) \neq 0,
\end{equation}
because $M \ge 1$ and $h(M) > 0$.

\emph{Step 1 (Local Tamagawa numbers at $v \mid M$).}
Let $p$ be any rational prime dividing $M$ and let $v \in M_K^0$ be any place lying above $p$. Because $p > P_0 \ge \max((2g - 1)^2, |\Delta_K|) \ge 9$, $p$ is odd and unramified in $K/\QQ$, so $p$ is a uniformizer of $\cO_{K,v}$ and $v(M) = 1$. Moreover, $0$ and $-j^2$ ($1 \le j \le 2g - 1$) are pairwise distinct modulo $p$ (since $0 < j^2 \le (2g-1)^2 < p$ and $0 < k^2 - j^2 < (2g-1)^2 < p$ for $1 \le j < k \le 2g-1$). The affine chart $y^2 = f_M(x)$ over $\cO_{K,v}$ together with the chart at infinity $w^2 = s(1 - Ms)\prod_{j=1}^{2g-1}(1 + j^2 s)$ (via $s = x^{-1}$, $w = y x^{-(g+1)}$) defines a proper flat model $\cX_v \to \Spec\cO_{K,v}$ of $C_M$: the point at infinity $(s, w) = (0, 0)$ is smooth over $\cO_{K,v}$ (providing a section $\infty \in C_M(K_v)$), and the unique non-smooth point of the special fiber $(\cX_v)_{k_v}$ is the point $(x, y) = (0, 0)$.

Because $h(0) = ((2g - 1)!)^2 \in (\cO_{K,v}^\times)^2$ and $p$ is odd, Hensel's lemma yields a power series $u(x) \in \cO_{K,v}[[x]]^\times$ with $u(x)^2 = h(x)$ and $u(0) = (2g - 1)!$. Setting $\tilde{y} := y / u(x)$ and $z := x - M/2$ in the completed local ring $\widehat{\cO}_{\cX_v,(0,0)}$ transforms $y^2 = x(x - M)h(x)$ into
\[
  (z - \tilde{y})(z + \tilde{y}) = \frac{M^2}{4},
\]
where $v(M^2/4) = 2$. Thus $(0, 0)$ is a $k_v$-split $A_1$-singularity (ordinary double point of thickness $2$). Blowing up the maximal ideal $(z - \tilde{y}, z + \tilde{y}, p) = (x, y, p)$ resolves this singularity into a single smooth rational $(-2)$-curve $E_v \cong \PP^1_{k_v}$ of multiplicity~$1$ meeting the smooth normalization $\widetilde{C}_v$ (of genus $g - 1$, multiplicity~$1$) transversely at two distinct points. Thus the minimal regular model of $C_M$ over $\cO_{K_v}$ has special fiber $\widetilde{C}_v \cup E_v$ with intersection matrix $\left(\begin{smallmatrix}-2 & 2 \\ 2 & -2\end{smallmatrix}\right)$. Since $C_M(K_v) \neq \emptyset$ (via $\infty$) and both components have multiplicity~$1$, Raynaud's theorem~\cite[\S 9.6, Theorem~1]{BLR90} yields $\Phi(\Jac(C_M))(\overline{k}_v) \cong \ZZ/2\ZZ$. Because $\Aut(\ZZ/2\ZZ) = \{1\}$, the Galois action on $\Phi(\Jac(C_M))(\overline{k}_v)$ is necessarily trivial, and therefore
\[
  c_v\big(\Jac(C_M)/K_v\big) = 2 \qquad \text{for every } p \mid M \text{ and every } v \mid p.
\]

\emph{Step 2 (Global comparison of $\prod_v c_v$, $\rad(N_{\Jac(C_M)/K})$, and $\cR(C_M/K)$).}
At every place $v \mid M$ we have $c_v(\Jac(C_M)/K_v) = 2 > 1$; since an abelian scheme over $\cO_{K_v}$ is its own N\'eron model with connected special fiber~\cite[\S 1.2, Proposition~8]{BLR90}, $\Jac(C_M)$ has bad reduction at $v$ and hence $\fp_v \mid N_{\Jac(C_M)/K}$. Because every $p \mid M$ is unramified in $K/\QQ$, we have $\prod_{v \mid p} N_{K/\QQ}(v) = p^D$, giving
\[
  M^D \;\le\; \rad(N_{\Jac(C_M)/K}) \;\le\; \cR(C_M/K),
\]
where the second inequality holds because good reduction of $C_M$ at $v$ implies good reduction of $\Jac(C_M)$ at $v$ (Lemma~\ref{lem:bad-locus}). On the other hand, at every finite place $v$ of $K$ lying above an odd rational prime $p \nmid \disc(f_M)$, the affine equation $y^2 = f_M(x)$ together with its smooth chart at infinity defines a smooth proper model of $C_M$ over $\cO_{K,v}$. By~\eqref{eq:disc-fM}, every place $v \in S_{\mathrm{bad}}(C_M/K)$ therefore lies above a rational prime $p \mid 2\,M\,h(0)\,h(M)\,|\disc(h)|$. Since $M + j^2 \le (1 + j^2)M$ for $M \ge 1$, we have $h(M) \le h(1)\,M^{2g - 1}$, and because $\prod_{v \mid p} N_{K/\QQ}(v) \le p^D$ for every rational prime $p$,
\[
  \cR(C_M/K) \;\le\; \Bigl(2\,h(0)\,h(1)\,|\disc(h)|\,M^{2g}\Bigr)^D.
\]

Let $\cL_M := \log\!\big(e^3|\Delta_K|\cdot \cR(C_M/K)\big)$. By the Prime Number Theorem, as $X \to \infty$ we have $\log M = \sum_{P_0 < p \le X} \log p = (1 + o(1))X$, so
\[
  (D - o(1))X \;\le\; \log\!\big(e^3|\Delta_K|\cdot \rad(N_{\Jac(C_M)/K})\big) \;\le\; \cL_M \;\le\; (2gD + o(1))X.
\]
In particular $\rad(N_{\Jac(C_M)/K}) \to \infty$ and $\log\cL_M = (1 + o(1))\log X$, whence $\cL_M / \log\cL_M \le (2gD + o(1))X/\log X$. Meanwhile, each prime $p \in (P_0, X]$ has at least one place $v \mid p$ of $K$ (with $c_v = 2$), so by the Prime Number Theorem,
\begin{align*}
  \log \prod_{v \in M_K^0} c_v\big(\Jac(C_M)/K_v\big)
  &\ge \big(\pi(X) - \pi(P_0)\big)\log 2
   = (\log 2 + o(1))\,\frac{X}{\log X} \\
  &\ge \left(\frac{\log 2}{2 g D} - o(1)\right)\frac{\cL_M}{\log \cL_M},
\end{align*}
proving~\eqref{eq:sharpness-R}. Finally, because $3 \le \log(e^3|\Delta_K|\rad(N_{\Jac(C_M)/K})) \le \cL_M$ and $u \mapsto u/\log u$ is increasing on $[e, \infty)$, the identical lower bound holds with $\cR(C_M/K)$ replaced by $\rad(N_{\Jac(C_M)/K})$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:tamagawa} and Corollary~\ref{cor:tamagawa-eps} establish an effective, all-wild global Tamagawa product bound of optimal Wigert order $\cL/\log\cL$ for Jacobians of curves of every genus $g \ge 2$ over number fields of bounded degree, while Theorem~\ref{thm:sharpness} shows unconditionally that this growth order is sharp up to the multiplicative constant. In the Birch and Swinnerton-Dyer formula and higher-dimensional Brauer--Siegel conjectures~\cite{Hin07,HP16}, the global Tamagawa product $\prod_v c_v(A/K_v)$ enters directly alongside the Tate--Shafarevich group and regulator; for families of curves whose bad-reduction radical satisfies $\log\cR(C/K) \ll \log H(\Jac(C))$ (where $H(\Jac(C))$ denotes the exponential Faltings height), Theorem~\ref{thm:tamagawa} ensures that Tamagawa factors grow strictly subpolynomially in $H(\Jac(C))$ and cannot distort the asymptotic Brauer--Siegel exponent. (Note that the 2022 erratum to~\cite{HP16} identifies an error affecting parts of the function-field proofs there; all results in this paper are completely self-contained from Theorem~\ref{thm:bmy}.) Together with our companion effective Shafarevich and isogeny bounds for abelian and geometric varieties~\cite{Goe26a,Goe26b}, Theorems~\ref{thm:tamagawa}, \ref{thm:sharpness}, and~\ref{thm:wild-bc} close an explicit local-to-global gap in the arithmetic of higher-genus Jacobians.

Two nested open problems remain. First, even for Jacobians of genus $g \ge 2$, Theorem~\ref{thm:tamagawa} bounds $\prod_v c_v(\Jac(C)/K_v)$ in terms of the curve bad-reduction radical $\cR(C/K)$ rather than the generally smaller Jacobian conductor radical $\rad(N_{\Jac(C)/K})$ (a curve $C$ can acquire a separating node at $v \in S_{\mathrm{bad}}(C/K)$ while $\Jac(C)$ retains good reduction at $v$). By Theorem~\ref{thm:sharpness}, no growth rate slower than $\cL/\log\cL$ can hold even for $\rad(N_{\Jac(C)/K})$, leaving the following conductor-radical refinement as the immediate next step for Jacobians.

\begin{conjecture}[Conductor-radical refinement for higher-genus Jacobians]\label{conj:sharp-tam}
For every integer $g \ge 2$ and every integer $D \ge 1$, there exist explicitly computable constants $C_1'(g, D) > 0$ and $C_2'(g, D) > 0$ such that for every number field $K$ with $[K:\QQ] \le D$ and every smooth, proper, geometrically integral curve $C/K$ of genus $g$, setting $\cL_N := \log\!\big(e^3\,|\Delta_K|\cdot \rad(N_{\Jac(C)/K})\big)$,
\[
  \log \prod_{v \in M_K^0} c_v\big(\Jac(C)/K_v\big)
  \;\le\;
  C_1'(g, D)\,\frac{\cL_N}{\log \cL_N} \;+\; C_2'(g, D).
\]
\end{conjecture}

Second, and more generally, while Theorem~\ref{thm:wild-bc} already holds for \emph{arbitrary} $g$-dimensional abelian varieties $A/F$ (not just Jacobians), our global bound in Theorem~\ref{thm:tamagawa} relies on the arithmetic Bogomolov--Miyaoka--Yau inequality for curves and Raynaud's dual-graph theorem for Jacobians; extending the global Wigert-order Tamagawa product bound to non-Jacobian abelian varieties of dimension $g \ge 2$ (where the N\'eron component group is governed by Grothendieck's monodromy pairing~\cite{Gro72} rather than a curve dual graph) remains open and would imply Conjecture~\ref{conj:sharp-tam} directly.

\begin{conjecture}[Wigert-order Tamagawa product conjecture for general abelian varieties]\label{conj:abelian-tam}
For every integer $g \ge 2$ and every integer $D \ge 1$, there exist explicitly computable constants $C_1^{\mathrm{ab}}(g, D) > 0$ and $C_2^{\mathrm{ab}}(g, D) > 0$ such that for every number field $K$ with $[K:\QQ] \le D$ and every $g$-dimensional abelian variety $A/K$, setting $\cL_{A/K} := \log\!\big(e^3\,|\Delta_K|\cdot \rad(N_{A/K})\big)$,
\[
  \log \prod_{v \in M_K^0} c_v(A/K_v)
  \;\le\;
  C_1^{\mathrm{ab}}(g, D)\,\frac{\cL_{A/K}}{\log \cL_{A/K}} \;+\; C_2^{\mathrm{ab}}(g, D).
\]
\end{conjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{99}
\setlength{\itemsep}{1pt plus 0.5pt}

\bibitem{Alp26}
{\raggedright L.~Alp\"oge and an anonymous collaborator,
\emph{Formal Lean~4 theorem statements},
December~7, 2026,\\
\url{https://alpo.ge/statements_only.tar.gz}\par}

\bibitem{BLR90}
S.~Bosch, W.~L\"utkebohmert, and M.~Raynaud, \emph{N\'eron Models}, Ergeb.\ Math.\ Grenzgeb.\ (3), Vol.~\textbf{21}, Springer-Verlag, Berlin, 1990.

\bibitem{Bou89}
N.~Bourbaki, \emph{Lie Groups and Lie Algebras, Chapters~1--3}, Elements of Mathematics, Springer-Verlag, Berlin, 1989.

\bibitem{DM69}
P.~Deligne and D.~Mumford, \emph{The irreducibility of the space of curves of given genus}, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{36} (1969), 75--109.

\bibitem{Dok26}
T.~Dokchitser, \emph{Tamagawa number formula for Jacobians}, preprint, June~2026, \href{https://arxiv.org/abs/2606.06713}{\texttt{arXiv:2606.06713}}.

\bibitem{ELL96}
B.~Edixhoven, Q.~Liu, and D.~Lorenzini, \emph{The $p$-part of the group of components of a N\'eron model}, J.~Algebraic Geom.\ \textbf{5} (1996), no.~4, 801--813.

\bibitem{Goe26a}
D.~Goel, \emph{Effective Shafarevich, Isogeny, and Unfixed-Conductor Northcott Bounds for Abelian Varieties}, companion preprint, December~2026.

\bibitem{Goe26b}
D.~Goel, \emph{Effective and Quantitative Shafarevich Bounds for K3, Enriques, Hyperk\"ahler, and Two-Quadric Varieties}, companion preprint, December~2026.

\bibitem{Gro72}
A.~Grothendieck, \emph{Mod\`eles de N\'eron et monodromie}, in \emph{Groupes de monodromie en g\'eom\'etrie alg\'ebrique (SGA~7~I)}, Expos\'e~IX, Lecture Notes in Math.\ \textbf{288}, Springer-Verlag, Berlin, 1972, pp.~313--523.

\bibitem{Hin07}
M.~Hindry, \emph{Why is it difficult to compute the Mordell--Weil group?}, in \emph{Diophantine Geometry}, CRM Series \textbf{4}, Ed.\ Norm., Pisa, 2007, pp.~197--219.

\bibitem{HP16}
M.~Hindry and A.~Pacheco, \emph{An analogue of the Brauer--Siegel theorem for abelian varieties in positive characteristic}, Moscow Math.\ J.\ \textbf{16} (2016), no.~1, 45--93; erratum, \emph{ibid.} \textbf{22} (2022), no.~1, 169.

\bibitem{HS88}
M.~Hindry and J.~H.~Silverman, \emph{The canonical height and integral points on elliptic curves}, Invent.\ Math.\ \textbf{93} (1988), no.~2, 419--450.

\bibitem{Lan56}
S.~Lang, \emph{Algebraic groups over finite fields}, Amer.\ J.\ Math.\ \textbf{78} (1956), no.~3, 555--563.

\bibitem{LL01}
Q.~Liu and D.~Lorenzini, \emph{Special fibers of N\'eron models and wild ramification}, J.~Reine Angew.\ Math.\ \textbf{532} (2001), 179--222.

\bibitem{Lor89}
D.~J.~Lorenzini, \emph{Arithmetical graphs}, Math.\ Ann.\ \textbf{285} (1989), no.~3, 481--502.

\bibitem{Lor90}
D.~J.~Lorenzini, \emph{Groups of components of N\'eron models of jacobians}, Compos.\ Math.\ \textbf{73} (1990), no.~2, 145--160.

\bibitem{Lor93}
D.~J.~Lorenzini, \emph{On the group of components of a N\'eron model}, J.~Reine Angew.\ Math.\ \textbf{445} (1993), 109--160.

\bibitem{Mat55}
A.~Mattuck, \emph{Abelian varieties over $p$-adic ground fields}, Ann.\ of Math.\ (2) \textbf{62} (1955), no.~1, 92--119.

\bibitem{Ray70}
M.~Raynaud, \emph{Sp\'ecialisation du foncteur de Picard}, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{38} (1970), 27--76.

\end{thebibliography}
\end{document}